\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=15pt]{geometry}
\usepackage{amsthm,amsmath,amssymb,graphicx,booktabs,xcolor,fancyhdr}
\usepackage[colorlinks,urlcolor=teal,citecolor=teal,linkcolor=teal]{hyperref}
\hypersetup{pdftitle={Decoding, Fisher information and memory at the entropy threshold of noisy Ramsey readout},pdfauthor={Ching-Ling Hsu}}
\definecolor{ink}{HTML}{17496C}
\newcommand{\E}{\mathbb E}
\newcommand{\vv}{\mathbf u}
\newcommand{\Z}{\mathbf Z}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\KK}{\mathcal K}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}\newtheorem{prop}{Proposition}
\begin{document}
{\LARGE\bfseries\color{ink}\raggedright Decoding, Fisher information and memory\\at the entropy threshold of noisy Ramsey readout\par}
\medskip
{\large\bfseries Ching-Ling Hsu\par}
Department of Physics, Chung Yuan Christian University, Taoyuan, Taiwan\\
\href{https://orcid.org/0000-0002-6600-3808}{ORCID 0000-0002-6600-3808}\quad
\href{mailto:chsu@cycu.edu.tw}{chsu@cycu.edu.tw}
\begin{abstract}
How much phase information survives when the ideal Ramsey bit string can no longer be decoded reliably? We study ideal reversible binary mixing before independent detector flips, with both phase and flip rate unknown. For random mixers satisfying a single-vector uniformity condition, we derive the joint limit of block recovery and the normalized Fisher information matrix, almost surely and uniformly on compact interior parameter sets. In the entropy window, the tangential information fraction equals the recovery probability limit $q=\Phi(a)$, while a censored Gaussian tail adds information in the normal direction. At criticality the two fractions are $1/2$ and $1/2+1/\pi$. On a moving arc of fixed window coordinate $a$, the same $q$ is the asymptotically optimal worst-case total variation error with no stored message. For allowed asymptotic error $\varepsilon$, the leading fixed-length cost in units of $\log_2 n$ is $1/2$ below $q$ and zero otherwise. The worst-case expected prefix cost in the same units is $(q-\varepsilon)_+/2$. Both costs are attainable from the noisy observation alone. At a 10\% flip rate, short noisy four-probe circuits at accurately centered settings can yield more phase information per probe than local readout. For the six-gate example at visibility $.998$ and gate replacement probability $.001$, the gain disappears near a $6.23\%$ flip rate as readout improves.
\end{abstract}

\section{What can one infer from a noisy bit string?}
A change in a measured population can reflect either a phase shift or a less reliable detector. A second analysis axis can resolve this ambiguity when source visibility is known. An alternative is to mix probes reversibly after sensing and before detection. A parity of three signal bits responds cubically to signal contrast but only linearly to subsequent detector contrast. How much phase precision survives when one must also learn that detector contrast?

Global controls can recover the noiseless precision limit under imperfect detection \cite{len,zhou}. We fix the sensing stage and allow one readout per probe without ancillary qubits. With perfect detection any invertible binary mixer merely permutes the observation space. With errors it can obscure precisely the excitation count needed to estimate phase. Conversely, failure to decode a whole string need not erase all phase information.

\textbf{Main result.} Theorem \ref{main} resolves the transition for the same known circuit, including any dependence between the circuit draws at different sizes. Low-surprisal input and error pairs are recoverable. High-surprisal types become indistinguishable, yet the event of entering that region carries a conditional score. Its contribution distinguishes perturbations normal to the entropy contour from tangential ones. A bound on total variation alone would leave these derivatives uncontrolled.

\textbf{Consequences for the record.} Theorems \ref{memory} and \ref{pack} construct a statistic of the noisy string and bound its storage cost. Theorem \ref{rates} connects the recovery curve to the cost of simulating the observed law. The encoder can achieve the leading rates available to an encoder told the true parameter, despite seeing only one noisy block. Section~\ref{sec:prior} distinguishes this observation-based construction from existing source coding and channel simulation results. Sections~\ref{sec:finite} and~\ref{sec:pair} examine finite blocks and two short circuits under explicit readout constraints.

\section{Measurement model and normalization}
Prepare $n$ independent copies of $(e^{i\theta}|0\rangle+e^{-i\theta}|1\rangle)/\sqrt 2$. After Hadamards and an ideal CNOT network the observed string obeys
\[
 Y=gX\oplus E,\qquad X_i\sim{\rm Bern}(p),\quad p=\sin^2\theta,\quad
 E_i\sim{\rm Bern}(m).
\]
All bits are independent before mixing. The fixed, known $g\in{\rm GL}(n,2)$ is reused. Assume $0<\theta<\pi/4$, $0<m<1/2$, common and stable across shots. Source contrast and basis rotations are known. Unknown input contrast can be confounded with phase. We use local Fisher information (FI), not global phase unwrapping.

\begin{prop} In this open domain both parameters are identifiable with nonsingular FI precisely when $g$ is not a coordinate permutation.\end{prop}

\begin{proof} Set $u=\cos 2\theta$, $b=1-2m$. For any nonzero binary mask $t$,
\[
 \E(-1)^{t^\top Y}=u^{|g^\top t|} b^{|t|}.
\]
The logarithms are linear in $(\log u,\log b)$. If all exponent pairs are proportional, $|g^\top t|=c|t|$ everywhere. Summing over masks gives $c=1$ by bijectivity, so every unit vector maps to a unit vector. Otherwise two independent moment equations recover the parameters and have full-rank Jacobian. Full support then gives positive definite FI. Permutations reveal only $ub$. \end{proof}

For a single CNOT, the two one-bit moments are $ub$ and $u^2b$. Dense circuits may make these moments extremely small. Identifiability alone gives no useful uniform sample bound.

\textbf{Reference normalization.} Write $K=|X|$, $J=|E|$ and
\[
 \Z=\left(\frac{K-np}{\sqrt{np(1-p)}},\frac{J-nm}{\sqrt{nm(1-m)}}\right)^\top,\quad
 D_n={\rm diag}\left(2\sqrt n,\sqrt{n/[m(1-m)]}\right).
\]
The complete-data score is $D_n\Z$ in the order $(\theta,m)$. Differentiating finite sums gives $R_g=D_n^{-1}F_gD_n^{-1}=\E_g[\E_g(\Z|Y)\E_g(\Z|Y)^\top]$. Thus $0\preceq R_g\preceq I_2$. The detector parameter has classical complete-data normalization, not probe QFI.

For any parameter-independent reduction $O$ of $Y$, write $R_g^O$ for its analog, with $R_g^Y=R_g$. For a unit vector $\mathbf w$ the conditional mean minimizes squared risk, giving
\begin{equation}
 \mathbf w^\top R_g^O\mathbf w=1-\inf_f\E_g(\mathbf w^\top\Z-f(O))^2 . \label{risk}
\end{equation}
The eigenvalues are those of the observed versus complete FI pencil, invariant under nonsingular reparameterization. For unknown $m$, the phase fraction and variance bound for regular locally unbiased joint estimation with $N_s$ independent shots and nonsingular FI are
\begin{equation}
 \eta(R)=R_{11}-R_{12}^2/R_{22},\qquad
 \operatorname{Var}(\hat\theta)\ge [4nN_s\eta(R)]^{-1}. \label{eff}
\end{equation}
We compute FI conditional on the mixer. Uniform $G$ means uniform over invertible matrices, not over gate lists or the full Clifford group.

\section{The joint crossover}
Let $h$ denote binary entropy in bits. With $\Phi,\varphi$ the standard normal cdf and density, set
\begin{align}
 v(z)&=z(1-z)\log_2^2[(1-z)/z],\quad V=v(p)+v(m),\\
 a_n&=\sqrt n[1-h(p)-h(m)]/\sqrt V,\quad
 \vv=(\sqrt{v(p)},\sqrt{v(m)})^\top/\sqrt V,\\
 \mathcal R(a,\vv)&=\Phi(a)I_2+\varphi(a)[\lambda(a)-a]\vv\vv^\top,\qquad
 \lambda(a)=\varphi(a)/\Phi(-a). \label{curve}
\end{align}
Let $S_g$ be the optimal probability of recovering $X$ from $Y$ with known parameters. A competing decoder knows only the parameter domain. For each $x$ set $e=y\oplus gx$, $k=|x|$, $j=|e|$, and minimize
\begin{equation}
 C(k,j)=n[h_-(k/n)+h_-(j/n)],\qquad
 h_-(z)=\begin{cases}h(z)&z\le 1/2,\\1&z>1/2.\end{cases}
 \label{decoder}
\end{equation}
This is the negative log supremum of the pair probability over the allowed parameters. A unique minimizer gives a guess of $X$ with success probability $U_g$ counting ties as errors. Store only its two counts, or a single tie symbol. More generally, store the two count-bin indices with integer width $w_n\ge1$, $w_n=o(\sqrt n)$, starting at zero. A tie always produces the same separate symbol, even when $w_n>1$ and all minimizers lie in one bin. Denote this statistic by $B_g$. It depends only on $Y,g,n$ and the chosen binning schedule. It uses no acceptance threshold.

\begin{thm}[Simultaneous recovery and FI]\label{main}
Draw $G_n\in\mathrm{GL}(n,2)$ with arbitrary dependence across sizes. At each size assume
\begin{equation}
 \Pr(G_n x=z)=(2^n-1)^{-1}\quad\text{for every }x,z\ne0. \label{orbit}
\end{equation} For every compact $\KK\subset(0,1/2)^2$, almost surely and in mean,
\begin{equation}
 \sup_{(p,m)\in\KK}
 \left\{|S_G-\Phi(a_n)|+|U_G-\Phi(a_n)|
 +\sum_{O\in\{Y,B_G\}}\|R_G^O-\mathcal R(a_n,\vv)\|_{\rm op}\right\}\to0 .
 \label{uni}
\end{equation}
One probability-one event works for all such compact sets and all admissible binning schedules simultaneously.
\end{thm}
\textbf{How much randomness?} Uniform invertible matrices satisfy (\ref{orbit}). Alternatively fix a binary basis of $\mathbb F_{2^n}$ and multiply by a uniformly chosen nonzero field element. For each $x\ne0$, exactly one multiplier sends it to a specified $z\ne0$. The choice requires an $n$-bit index, compared with $\log_2|\mathrm{GL}(n,2)|=n^2+O(1)$ bits for the full ensemble. This concerns the description of the mixer alone. The index excludes zero. Exact sampling can reject the zero word and redraw. Synthesis can still require many gates. No independence between images of distinct vectors is required.

At a fixed interior point the FI limits are $I_2$ below the entropy threshold and zero above. At the boundary the smaller eigenvalue is $1/2$, the larger $1/2+1/\pi$. In a finite window the former is $r_-=\Phi(a)$, and the latter $r_+=r_-+\varphi(a)[\lambda(a)-a]$ exceeds it because $\lambda(a)=\E[D|D>a]>a$ for standard normal $D$. In particular
\begin{equation}
 \eta_\infty=\frac{r_-r_+}{r_-+(r_+-r_-)v(m)/V}.
\end{equation}
The direction $\vv$ is normal to the entropy contour in complete-information coordinates, since multiplying the entropy gradient in $(p,m)$ by $\mathrm{diag}(\sqrt{p(1-p)},\sqrt{m(1-m)})$ gives $\sqrt V\vv$. A tangent perturbation changes membership in the unresolved tail only to second order. A normal perturbation changes its probability to first order, even when the detailed record is lost. Below threshold $\eta\to1$, exceeding the independent local bound $(1-2m)^2$ for ideal gates.

At fixed $m$ near the critical phase $\theta_c$, $a_n=-2u_1(\theta_c,m)\sqrt n(\theta-\theta_c)+o(1)$ for $O(n^{-1/2})$ offsets, where $u_1$ is the first component of $\vv$. The transition therefore occurs on the scale of the standard quantum limit.

\begin{thm}[Reconstructing the observed law]\label{memory}
There is a parameter-independent randomized map $L_{g,n}$ from $B_g$ to a synthetic string such that, with the same uniformity and modes of convergence,
\[
 \sup_{(p,m)\in\KK}\big\|L_{G,n}P_{p,m}^{B_G|G}-P_{p,m}^{Y|G}\big\|_{\TV}\to0 .
\]
Choosing $w_n=\max(1,\lfloor\sqrt n/\log_2(n+1)\rfloor)$ uses at most $\log_2 n+2\log_2\log_2 n+O(1)$ bits. If $\KK$ contains a rectangle of positive area strictly below threshold, any such uniformly vanishing simulation error needs at least $(1-o(1))\log_2 n$ fixed-length bits.
\end{thm}
The encoder and simulator may depend on the known mixer and the prescribed family, with no access to the true parameter. The converse holds for almost every mixer sequence, and also for deterministic length budgets with vanishing expected uniform error. The map simulates a fresh observation in distribution. Storage here is terminal storage after reading a whole block. The result gives no bound on working memory, decoding time or error under arbitrarily many repetitions. We prove FI preservation separately since vanishing total variation alone need not control derivatives.

\section{Why the observation separates into two regimes}
Put $M=2^n$, $W=(X,E)$, $T=(K,J)$, $I=-\log_2 P(W)$ and $t=10\log_2(n+1)$. We use $t$ only for analysis and reconstruction. Its coefficient is conservative. The summability argument below works for any fixed coefficient greater than eight. Define
\[
 L=\{I<n-t\},\quad H=\{I>n+t\},\quad
 A=\{C(T)<n-t\}.
\]
A bin is called safe if every type in it belongs to $A$. Let $D_0$ be the union of safe bins in type space. We identify type events with the corresponding events for $W$. Because $C\le I$, $L\subseteq A$.

\begin{lem}[Parameter-free random error bounds]\label{bounds}
Let $b_g$ be the probability that a pair in $A$ other than the actual $W$ produces the observation. Write $Q_{g,T}$ for the output law conditional on the type and $U$ for uniform output. Define
\[
 d_g=\sum_{T\in H}P(T)\|Q_{g,T}-U\|_1.
\]
Almost surely $n\sup_{p,m}(b_G+d_G)\to0$ on the open domain.
\end{lem}
\begin{proof}
For any two distinct pairs the collision probability is at most $1/(M-1)$: a nonzero input difference maps uniformly to nonzero strings, and equal inputs with different errors cannot collide. The $N_T=\binom nk\binom nj$ members of a type are equiprobable and $N_T\le 2^{C(T)}$. Hence $|A|\le(n+1)^2M2^{-t}$ counting pairs. Let $b_{g,T}$ denote the conditional probability of a competing pair given the actual type $T$. This quantity is parameter independent because the conditional distribution is uniform. Thus $b_g\le\max_T b_{g,T}$. Given any actual type the expected collision probability is at most $|A|/(M-1)$. Maximizing over the actual type costs at most a further $(n+1)^2$ by summation. This controls every prior on the types simultaneously.
\[
 \E_G\sup_{p,m} b_G\le\E_G\max_T b_{G,T}\le(n+1)^4 2^{-t}\frac{M}{M-1}
 =(n+1)^{-6}\frac{M}{M-1}.
\]

For the second assertion, expanding the collision sum gives
\[
 \E_G\sum_y(Q_{G,T}(y)-M^{-1})^2\le N_T^{-1}+1/[M(M-1)].
\]
Diagonal pairs contribute $1/N_T$, others at most $1/(M-1)$ in total, and centering subtracts $1/M$. Cauchy--Schwarz and Jensen's inequality yield
\[
 \E_G\|Q_{G,T}-U\|_1\le\sqrt{M\E_G\|Q_{G,T}-U\|_2^2}
 \le\sqrt{M/N_T}+(M-1)^{-1/2}.
\]
For $T\in H$, its probability is at most $\min(1,N_T2^{-t}/M)$. Hence
\[
 d_g\le \sum_{T}\min(1,N_T2^{-t}/M)\|Q_{g,T}-U\|_1 .
\]
This sum over all types and the preceding maximum are measurable, parameter-independent bounds, even though $H$ varies with the parameters. Taking expectations gives
\[
 \E_G\sup_{p,m}d_G\le(n+1)^2[2^{-t/2}+(M-1)^{-1/2}]= (n+1)^{-3}+(n+1)^2(M-1)^{-1/2},
\]
using $\min(1,x)\le\sqrt x$ on the first term. After multiplication by $n$ the bounds are $O(n^{-5})$ and $O(n^{-2})$, respectively, hence summable. Tonelli's theorem gives the claim.
\end{proof}

\begin{lem}[Negligible transition band]\label{band}
Uniformly on $\KK$, $D_0$ differs from $L$ by probability $o(1)$, and $D_0^c$ differs from $H$ by probability $o(1)$. The same holds weighted by $1+\|\Z\|^2$.
\end{lem}
\begin{proof}
Write $I$ as a sum of $n$ independent, identically distributed single-pair information variables. On $\KK$ their centered third absolute moments are uniformly bounded and their variance $V$ is bounded away from zero. The Berry--Esseen inequality therefore gives
\[
 \sup_{x\in\mathbb R}\left|P\!\left(\frac{I-\E I}{\sqrt{nV}}\le x\right)-\Phi(x)\right|
 \le C_\KK n^{-1/2}.
\]
Since the standard normal density is bounded, for any $r\ge0$ we have
\[
 \sup_{(p,m)\in\KK}\sup_{z\in\mathbb R}P(|I-z|\le r)
 \le C'_\KK(1+r)/\sqrt n .
\]
This also covers cuts escaping in standardized coordinates.

Enclose $\KK$ strictly inside a compact rectangle in the open domain. Let $E_n$ require that both empirical frequencies and their entire bin lie there. Since $w_n/n\to0$, Hoeffding's inequality gives $P(E_n^c)\le4e^{-cn}$ for some common $c>0$ eventually. On $E_n$, $I-C$ equals $n$ times the sum of the two binary relative entropies in bits. Taylor's theorem bounds it by $C_1\|\Z\|^2$, uniformly. The variation of $C$ across the bin is at most $C_2 w_n$ by bounded derivatives. Thus outside $E_n^c$ and $\{I-C>n^{1/4}\}$, both symmetric differences are contained in
\[
 |I-n|\le t+n^{1/4}+C_2w_n .
\]
This width is $o(\sqrt n)$. Since $\E\|\Z\|^2=2$, Markov's inequality gives
\[
 P(I-C>n^{1/4},E_n)\le 2C_1n^{-1/4}.
\]
For any exceptional event $B$,
\[
 \E[1+\|\Z\|^2;B]\le P(B)^{1/2}\big[\E(1+\|\Z\|^2)^2\big]^{1/2}.
\]
The second factor is uniformly bounded by the standardized binomial fourth moments. The probability bounds above thus give both weighted claims uniformly.
\end{proof}

\subsection{Proof of Theorem \ref{main}}
On the event of no competing pair in $A$, the true pair is the unique minimizer of (\ref{decoder}) whenever it belongs to $A$. Each output permits at most one correct pair for a deterministic decoder. Every high pair has mass below $2^{-t}/M$. Thus
\[
 P(L)-b_g\le U_g\le S_g\le P(H^c)+2^{-t}.
\]
This proves both success limits by Lemmas \ref{bounds}--\ref{band} and the uniform normal approximation there, since $(I-\E I)/\sqrt{nV}=\vv^\top\Z$.

Fix a unit vector $\mathbf w$, write $Z=\mathbf w^\top\Z$ and $A_n=\max|Z|=O_\KK(\sqrt n)$. Use $\E[Z;H]$ for expectation with an indicator. Let $\mu=\E[Z|H]$ or zero if empty. An oracle reveals the event label and the pair outside $H$. The remaining risk on $H$ can only be smaller than the original risk. Clip predictions to $[-A_n,A_n]$. Replacing the joint subprobability on $H$ by $P(T)\mathbf1_H U$ changes each squared risk by at most $4A_n^2d_g$. The optimal prediction under this product law is $\mu$. By (\ref{risk}),
\begin{equation}
 \mathbf w^\top R_g^Y \mathbf w\le 1-\E[(Z-\mu)^2;H]+4A_n^2d_g . \label{upper}
\end{equation}
Here and below cut sets are fixed at the evaluation point. No moving indicator is differentiated.

For the reverse bound use only $B_g$. On a safe reported bin predict the standardized score of a representative count pair in that bin. Otherwise predict $\mu$. Outside collisions a safe report occurs exactly on $D_0$, where the score error is $O_\KK(w_n/\sqrt n)$. A collision costs at most $4A_n^2$. Thus
\begin{equation}
 \mathbf w^\top R_g^{B_g} \mathbf w\ge
 1-\E[(Z-\mu)^2;D_0^c]-O_\KK(w_n^2/n)-4A_n^2 b_g .
 \label{lower}
\end{equation}
The predictor may use the evaluation point in the risk identity. The actual compressed statistic does not. Data processing orders the two matrices.

From any parameter sequence in $\KK$ extract a subsequence on which the parameters converge and $a_n$ converges in the extended real line. Along it $\Z$ converges in distribution to a standard bivariate normal by the two independent binomial central limit theorems. If $a_n\to a$ finite, $P(H)\to\Phi(-a)>0$ and $\mu$ stays bounded. The two bounds coincide asymptotically. For $N\sim{\cal N}(0,I_2)$, $D=\vv^\top N$ with $\vv$ now at the limiting point, their common limit is the quadratic form of
\begin{equation}
 \E[NN^\top;D<a]+\frac{\E[N;D>a]\E[N;D>a]^\top}{\Phi(-a)} . \label{cens}
\end{equation}
Convergence of the truncated moments follows from zero boundary mass and uniform integrability. Decompose $N=\vv D+N_\perp$ with independent residual covariance $I_2-\vv\vv^\top$. Integration gives $\E[D;D>a]=\varphi(a)$ and $\E[D^2;D<a]=\Phi(a)-a\varphi(a)$, proving (\ref{curve}). The second term of (\ref{cens}) is information carried by membership in the upper region. It is not the entire difference between the larger eigenvalue and block success.

For $a_n\to-\infty$, $P(H)\to1$ and (\ref{upper}) tends to zero. For $a_n\to+\infty$ use zero instead of $\mu$ in the lower predictor. Then the loss on $D_0^c$ vanishes by the fourth-moment bound. These match the continuous endpoints of (\ref{cens}). Indeed, $\varphi(a)[\lambda(a)-a]\to0$ at both ends, since $\lambda(a)\to0$ as $a\to-\infty$ and the normal Mills bounds give $0<\lambda(a)-a<1/a$ for $a>0$.

For either symmetric matrix error $\mathsf{E}$ in (\ref{uni}), put $r=(e_1+e_2)/\sqrt2$. Then
\[
 \mathsf{E}_{12}=r^\top \mathsf{E}r-(\mathsf{E}_{11}+\mathsf{E}_{22})/2 .
\]
If the absolute quadratic errors on $e_1,e_2,r$ are at most $\delta$, then $|\mathsf{E}_{12}|\le2\delta$ and the maximum absolute row sum bounds $\|\mathsf{E}\|_{\rm op}$ by $3\delta$.

Neither $b_g$ nor $d_g$ depends on $w_n$. Thus Lemma \ref{bounds} supplies one probability-one event for all schedules. On that event the transition band in Lemma \ref{band} and the deterministic $O_\KK(w_n^2/n)$ term in (\ref{lower}) are negligible for each admissible schedule. The subsequence argument gives uniformity on $\KK$ for each such choice, with no common rate over schedules. Boundedness gives convergence in mean. \hfill$\square$

\subsection{Proof of Theorem \ref{memory}}
Here is an explicit reverse channel. If a safe bin is reported, sample a count pair uniformly in that bin, including the truncated last bin when applicable. Given those counts, independently sample a uniform input and uniform error string at their respective weights and output their mixed sum. For all other reports output a uniform string. This rule uses no parameters.

Compare first to an ideal report that gives the true bin on $D_0$ and a flag otherwise, merging all unsafe reports into that flag. By coupling, replacing the merged report by this ideal one costs at most $b_g$ in total variation. On $D_0^c$ replacing the output by uniform costs at most $d_g/2+P(D_0^c\setminus H)$, which vanishes uniformly. On $D_0$ the sole difference is replacing the type probabilities by their within-bin averages. The conditional law given a type is independent of the parameters.

For any mass function $f$ on consecutive integers, replacing values by their bin means has $\ell^1$ cost at most $w_n\sum_i |f(i+1)-f(i)|$, by bounding the range on each bin. For a binomial this sum is at most twice its maximum mass by unimodality, hence $O_\KK(n^{-1/2})$ by Stirling's bounds. Apply the averaging one coordinate at a time to the independent count law. Restriction to a union of whole bins cannot increase the cost. The total discrepancy is $O_\KK(w_n/\sqrt n)+o(1)$, proving the simulation assertion. Counting bins gives the stated upper bound.

The converse follows from the packing bound below applied to a fixed rectangle. \hfill$\square$

\section{How much of the parameter family must be stored?}
Let $\mathcal P_n$ be a specified nonempty compact subset of the same fixed interior compact set $\KK$. It may shrink with $n$. We charge $\ell_n=\lceil\log_2 L_n\rceil$ bits for one of $L_n$ messages. A scheme consists of a randomized encoder of $Y$ and a decoder producing $\widetilde Y$ from the message. Both may use the known mixer, the prescribed family and independent shared randomness. Neither is given the true parameter. For a known mixer $g$, define the one-block total variation (TV) error by
\[
 e_n(g)=\sup_{\xi\in\mathcal P_n}\|P_\xi^{\widetilde Y\mid G=g}-P_\xi^{Y\mid G=g}\|_{\TV}.
\]
For a fixed mixer sequence success means $e_n(g_n)\to0$. The almost-sure formulation requires this for almost every sequence. The mean formulation requires $\E_G e_n(G)\to0$ with deterministic length budgets. Define
\[
 \mathcal D_n(c)=\{(p,m)\in\mathcal P_n:a_n\ge-c\},\quad
 M_n(c)=\max\{1,\operatorname{pack}_{1/\sqrt n}(\mathcal D_n(c))\},
\]
where packing counts points mutually separated by at least the stated distance in the maximum norm. The cutoff uses only the family and the design, never the unknown true point.

\begin{thm}[Packing bounds for noisy records]\label{pack}
For each fixed $c\ge0$ and each successful scheme, for all sufficiently large $n$ (the starting index may depend on the scheme and mixer sequence),
\[
 \ell_n\ge\log_2 M_n(c)-O_c(1).
\]
For any $s_n\to\infty$ with $s_n=o(\sqrt n)$ there exists a scheme with
\[
 \ell_n\le\log_2 M_n(s_n)+4\log_2 s_n+O(1).
\]
The constant in the lower bound may depend on $c$ and $\KK$. The upper additive constant is independent of the shape and connectivity of $\mathcal P_n$. For fixed $\KK$ and schedule $s_n$, the upper construction may use the family, but its TV bound tends to zero uniformly over all such families. The bounds have the almost-sure and mean interpretations of Theorem \ref{memory}. The achieving statistic also preserves the normalized FI limit in (\ref{uni}) on $\mathcal P_n$, with derivatives taken in the ambient model and the design held fixed.
\end{thm}

\begin{proof}
\textit{Lower bound.} Choose a maximal packing at separation $r/\sqrt n$ in $\mathcal D_n(c)$, for a fixed large $r$. When nonempty it has at least $M_n(c)/O_r(1)$ points, since one square of radius $r/\sqrt n$ covers only $O_r(1)$ points at the finer separation. By Theorem \ref{main}, the universal decoder succeeds with probability at least $\Phi(-c)-o(1)$ at every point. On success it recovers both counts. The probability that either true frequency misses its mean by at least $r/(2\sqrt n)$ is at most $4e^{-r^2/2}$. Choose $r$ so this is less than $\Phi(-c)/2$. Rounding to the nearest packing point therefore succeeds with probability bounded away from zero. Uniform TV simulation preserves this lower bound up to $o(1)$.

Under a uniform prior on $J_n$ points, a decision via $L_n$ messages succeeds with probability at most $J_n^{-1}\sum_j\max_i P(j|i)\le L_n/J_n$, where $j$ indexes messages and $i$ indexes points. This remains true conditionally on the known mixer and any independent shared randomness. Taking expectations proves the mean version for a deterministic budget. The empty case is trivial. The argument allows even an encoder told the true point. This lower bound fixes $c$. It gives no uniform remainder for replacing $c$ by a growing cutoff in the converse.

\textit{Upper bound.} Use $w_n=\max(1,\lfloor\sqrt n/s_n\rfloor)$. Retain only safe reported bins whose frequency rectangles intersect the $s_n/\sqrt n$ neighborhood of $\mathcal D_n(s_n)$. Merge everything else into one flag and use the same reverse channel as before. A maximal fine packing covers the retained region after enlarging each square to radius $(1+s_n)/\sqrt n$. The bin side is of order $1/(s_n\sqrt n)$, so at most $O(s_n^4)$ bins per square suffice, including boundary bins.

For a true point in $\mathcal D_n(s_n)$, a safe true bin can be dropped only if one empirical frequency deviates by more than $s_n/\sqrt n$, of probability at most $4e^{-2s_n^2}$. Outside that set, $D_0\subseteq\{I<n\}\cup(D_0\setminus L)$ has probability $o(1)$ uniformly by Chebyshev's inequality and Lemma \ref{band}. In both cases the probability of losing a safe report is bounded by the corresponding probability plus $b_g$. Let $\delta_n$ be the supremum on $\KK$ of the original reverse-channel TV error plus $P(D_0\triangle L)$. Coupling the two reports and using $P(I<n)\le s_n^{-2}$ outside $\mathcal D_n(s_n)$ gives
\[
 \sup_{\xi\in\mathcal P_n}\|P_\xi^{\widetilde Y}-P_\xi^Y\|_{\TV}
 \le\delta_n+4e^{-2s_n^2}+s_n^{-2}+\sup_\KK b_g=o(1).
\]
 For FI use the lower predictor of (\ref{lower}) with the flag prediction on discarded bins. Along subsequences with finite limiting $a$ or $a\to-\infty$ this prediction is bounded, and for $a\to+\infty$ use zero. The extra loss on discarded true bins tends to zero by the fourth moment bound, with collisions still charged $4A_n^2b_g$. The upper bound (\ref{upper}) is unchanged.
\end{proof}

\textbf{Consequences.} Put $\Delta=h(p)+h(m)-1$, so $a_n=-\sqrt n\,\Delta/\sqrt V$. On any fixed interior patch the coordinates $(p,\Delta)$ are bi-Lipschitz because $h'(m)$ stays positive and bounded. Take a nondegenerate fixed interval in $p$ and a sufficiently small $d>0$ so that the indicated bands remain in that patch. The table gives matching leading coefficients, achievable with $s_n=\log_2(n+1)$.

\begin{center}\small
\begin{tabular}{ll}\toprule
Prescribed family & Leading bits divided by $\log_2 n$\\\midrule
Fixed rectangle with $\Delta<0$ & $1$\\
Band $|\Delta|\le d n^{-\beta}$, $\beta\ge0$ & $\tfrac12+(\tfrac12-\beta)_+$\\
Critical arc $\Delta=0$ & $1/2$\\
Fixed strip $0\le\Delta\le d$ & $1/2$\\
Family separated by $\Delta\ge d$ & $0$ (one message)\\\bottomrule
\end{tabular}
\end{center}
Indeed, the nonpositive half of the band already packs order $\sqrt n(1+n^{1/2-\beta})$ points, as does the entire band. For the one-sided strip the arc supplies the lower bound and the retained width is $O(s_n/\sqrt n)$, giving at most $O(\sqrt n(1+s_n))$ packing points. With a positive gap the output is uniformly close to uniform by $d_g/2+P(H^c)\to0$, so a simulator needs no message and the FI limit is zero.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{memory.pdf}
\caption{Leading memory cost for three positive-area families in $(p,\Delta)$ coordinates. Shading marks the prescribed family. Green marks the portion retained for packing, with a schematic upper edge of order $s_n/\sqrt n$ above the dashed threshold. In B this layer narrows with block size. In C the entire family eventually lies outside it.}\label{fig:family}
\end{figure}
Figure~\ref{fig:family} illustrates the role of the boundary. The half coefficient on an arc alone reflects its dimension. The one-sided strip is more informative physically. It has positive area, yet only a boundary layer contributes to leading storage. A fixed neighborhood extending below the threshold restores the full coefficient. These are family-level simulation costs. They do not assign a memory requirement to an isolated known parameter. For $N_s$ independent repetitions a per-block TV error $\delta_n$ gives at most $N_s\delta_n$ by coupling. No rate for growing $N_s$ is inferred here.

\section{An error threshold and two costs of storing a record}\label{sec:rates}
A block of fixed memory must accommodate every report. A recorder with a prefix code pays for a long report only when it occurs. This distinction matters when an appreciable fraction of the block laws can be simulated by a common distribution. Theorem \ref{pack} counts actual fixed-length bits $\ell_n$ for vanishing error. Here we optimize the limiting cost in units of $\log_2 n$ at a prescribed error tolerance, for both fixed and expected lengths.

\subsection{Experiment and resource convention}
Fix a nondegenerate closed interval of $p$ strictly inside $(0,1/2)$, and let $m_0(p)$ solve $h(m_0(p))=1-h(p)$. For a finite real $a$ consider the moving arc
\[
 \Gamma_n(a)=\{(p,m_n(p)):a_n(p,m_n(p))=a\},\qquad q=\Phi(a).
\]
Use the branch near $m_0$. The equation is $\Delta+a\sqrt{V/n}=0$. Its derivative in $m$ is bounded away from zero near the compact arc for large $n$. The implicit function theorem gives existence, uniqueness there and uniformly bounded slopes. We also allow a one-sided strip from this arc to $\Delta=d$ for fixed small $d>0$, using the same $p$ interval and a common interior compact patch. Throughout this strip $a_n\le a$ eventually, by monotonicity of $\Delta+a\sqrt{V/n}$ in $m$. The arc is included. Denote either family by $\mathcal W_n$.

For a fixed known mixer sequence, the only parameter-dependent input to the encoder is one observation $Y$. The design may use the mixer, $n$, the family, $a$ and the error budget $\varepsilon$, but the true point is unknown. The decoder receives a message and produces a synthetic string $\widetilde Y$. Randomness is free and any shared seed is independent of the experiment. Write
\[
 e_n=\sup_{\xi\in\mathcal W_n}\|P_\xi^{\widetilde Y}-P_\xi^Y\|_{\TV},
 \qquad \|P-Q\|_{\TV}=\tfrac12\|P-Q\|_1 .
\]
For $0\le\varepsilon\le1$ require $\limsup_n e_n\le\varepsilon$. Define $R_{\rm fix}$ and $R_{\rm av}$ as the infima over such schemes of the limsup of the cost normalized by $\log_2 n$. The first cost is the fixed message length. For the second, use a prefix-free binary code for each shared seed and take the largest expected length over $\mathcal W_n$ (a supremum). Messages and seeds are jointly measurable, codebooks are finite or countable, and expectations include the observation, private randomization and shared seed. An empty message is allowed for a one-symbol code. These are uniform single-block simulation criteria. We do not require a coupling to the original realization.

\begin{thm}[Memory at a moving entropy boundary]\label{rates}
On the probability-one event of Lemma \ref{bounds}, for either family and every fixed finite $a$,
\begin{equation}
 \boxed{\quad R_{\rm fix}(\varepsilon)=\tfrac12\mathbf 1\{\varepsilon<q\},
 \qquad R_{\rm av}(\varepsilon)=\tfrac12(q-\varepsilon)_+ .\quad}
 \label{split}
\end{equation}
Here $(x)_+=\max(x,0)$. The worst-case TV error of generating uniform strings without a message tends to $q$, and no message-free scheme improves that limit. At $\varepsilon=0$ the achieving records also preserve the normalized FI limit of Theorem \ref{main}.
\end{thm}

\begin{proof}
\textit{A common part of the observation law.} Recall that $U$ denotes the uniform law on strings. Splitting the output into the parts on $H$ and $H^c$ gives
\[
 \|P_\xi^Y-U\|_{\TV}
 \le \tfrac12 d_g + P_\xi(H^c) \le q+o(1)
\]
uniformly by Lemmas \ref{bounds} and \ref{band} and the information central limit argument. For the matching lower bound take any point on the arc. The image of all pairs in $L$ has at most $2^{n-t}$ elements since each such pair has mass greater than $2^{t-n}$. The image has output mass at least $P_\xi(L)=q+o(1)$ and uniform mass at most $2^{-t}$. This also proves pointwise convergence uniformly along the arc.

\textit{Sending only the informative reports.} In Theorem \ref{pack} take $s_n=\log_2(n+1)$. Within the strip the retained parameter set has $|\Delta|=O(s_n/\sqrt n)$ and hence $M_n(s_n)=O(\sqrt n(1+s_n))$. This bound covers the moving arc too. Each retained bin therefore needs at most $k_n=\tfrac12\log_2 n+O(\log\log n)$ bits. The probability $\rho_\xi$ of a retained nonflag report is at most
\[
 P_\xi(D_0)+b_g\le P_\xi(L)+o(1)\le q+o(1).
\]
With no additional erasures the scheme has $e_n=o(1)$. In a prefix code use one bit to signal a retained bin, followed only then by its $k_n$-bit index. Independently erase a retained bin with probability $\tau=\min(1,\varepsilon/q)$, sending the flag instead. The decoder uses the original reverse channel, including the uniform fallback. By coupling, extra TV cost is at most $\tau\rho_\xi$, and expected length is at most $1+(1-\tau)\rho_\xi k_n$. This proves the expected-length upper bound. For the fixed-length scheme use all retained bins when $\varepsilon<q$, and no message otherwise. At equality the limsup convention is essential. No FI guarantee is inferred for the additional erasures.

\textit{Converse for both budgets.} On $\Gamma_n(a)$ place a grid in $p$ of spacing $\log_2(n)/\sqrt n$, with $J_n$ points. Let $I_*$ be a uniform grid index. By Theorem \ref{main} decoding and rounding the inferred excitation frequency identifies $I_*$ with probability at least $q-o(1)$, since the unconditional probability of a true frequency error beyond half a grid spacing vanishes by Hoeffding. Thus the same decision on a simulated string succeeds with probability $P_s\ge q-e_n-o(1)$. A fixed alphabet of size $L_n$ gives $P_s\le L_n/J_n$ even with shared randomness. As $\log_2 J_n=\tfrac12\log_2 n-O(\log\log n)$, $\limsup_n\ell_n/\log_2 n<1/2$ forces $\liminf e_n\ge q$.

In particular, every message-free simulator has $L_n=1$, so
\[
 q-e_n-o(1)\le P_s\le 1/J_n,\qquad \liminf_n e_n\ge q .
\]
This applies to any common output law, even with shared randomness. The uniform law supplies the matching upper bound.

For message $B$ and independent shared seed $S$, Fano's inequality, data processing and the prefix inequality give, in bits,
\[
 P_s\log_2 J_n-1\le I(I_*;\widetilde Y)
 \le I(I_*;B,S)\le H(B|S)\le \E[|B|].
\]
The grid average cannot exceed the worst-case expected length. Dividing by $\log_2 n$ proves the second converse. Both lower bounds on normalized lengths hold also for the liminf under the stated limsup error constraint, by applying these inequalities on any subsequence. Neither converse needs the restriction that the encoder sees only the observation.
\end{proof}

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{window.pdf}
\caption{Analytic limits from Theorem \ref{rates}. A. For each fixed $a$, the zero-bit error is $q=\Phi(a)$. With vanishing error, the fixed rate stays at $1/2$ while the expected rate tracks $q/2$. B. On the critical arc the open circle excludes the endpoint from the upper branch. The filled point uses the limsup error convention.}\label{fig:rates}
\end{figure}

\textbf{Consequences for sensing.} In Fig.~\ref{fig:rates}, at $a=0$ the two coefficients at vanishing error are $1/2$ and $1/4$. The same $q$ is the tangential FI fraction on the arc in the limit, since the moving arcs converge in slope to the critical contour. The normal fraction has the extra term in (\ref{curve}). For fixed lengths below rate $1/2$, optimal asymptotic error is $q<1$. The full-error strong converse therefore fails here, as can happen in coding problems with mixed sources (Section~\ref{sec:prior}). This is a statement about simulation error. It does not identify the probability of recovering a latent pair with the TV error of every code.

\textbf{Why the order of limits matters.} Even if $a$ is very negative, a fixed $q>0$ suffices for the grid converse at vanishing error. A family separated on the high-entropy side instead has $a_n\to-\infty$ uniformly, and zero bits suffice. At finite sizes, flag bits, index overhead and the conservative safety threshold can dominate the leading terms.

\section{What is specific to this readout problem?}\label{sec:prior}
\textbf{Coding.} The location and width of the entropy window have classical antecedents. In particular the binary almost-lossless specialization of joint source--channel dispersion \cite[Theorem 15]{kv} uses the sum of source and channel variances. Universal decoding, output independence under random binning and code smoothing are established techniques \cite{merhav,osrb,smooth}. Here the random map is restricted to $[G\ I_n]$. We track the posterior score covariance and block success for the same draw. Uniformity of the output alone would not bound its parameter derivatives. The type-wise estimate in Lemma \ref{bounds} supplies the missing control.

\textbf{Statistical compression.} Our proof uses established ideas of quantization, packing and testing \cite{hayashi,yang,haussler}. Hayashi and Tan \cite[Theorem 1 and Eqs.~(6)--(7)]{hayashi} treat regular i.i.d.\ experiments with prior-averaged error. Their variational distance is twice our TV, and their fixed-length coefficient is $d/2$ for every allowed distance below the maximum under their hypotheses. We also quantize a statistic and randomize within cells. Here the true counts are hidden. The bounds on collisions and smoothing justify treating one part of the law as common across parameters. We require uniform error. To compare at the critical arc, even a prior average over that arc cannot restore a full-error strong converse, since the uniform simulator already achieves worst-case error $1/2+o(1)$. This does not contradict the regular i.i.d.\ result.

Merhav and Weinberger \cite{mw} study simulating a source from training data with a randomness budget and a dependence objective. Here randomness is free and the resource is a message about the observed record. Savings by allowing errors in variable-length source coding have classical precedents \cite{kpv}. Our loss measures the output law rather than fidelity to a realized source sequence. The distinctive step in (\ref{split}) is deriving the weight $q$ of the informative reports from the noisy mixer and matching it to a uniform testing converse.

\textbf{Channel simulation and mixtures.} When the encoder knows $\xi$, simulating $\xi\mapsto P_\xi^Y$ is a one-shot channel simulation problem. For general finite channels, Cao, Ramakrishnan, Berta and Tomamichel \cite{cao} bound fixed-length cost using smooth channel max-information. Li and El Gamal \cite{li} connect functional representation to variable-length simulation. Our criterion takes worst-case expected length. The converses in Section \ref{sec:rates} apply to an informed encoder, while the construction detects the reports worth sending from $Y$ itself. Hence revealing the parameter to the encoder does not lower either leading coefficient.

Mixed sources already exhibit error-dependent coding laws. See Yagi and Han \cite{yagi} on variable-length resolvability and source coding for mixtures. Their randomness budget differs from the message budget here. We do not claim the step or the linear tradeoff as general coding phenomena. In our experiment, the split arises from the independent input and flip processes under a fixed mixer. On the arc, the same weight controls recovery, tangent information and the error of a common simulator. On the strip it is the boundary that sets the worst-case cost.

\textbf{Monitored sensing.} Sheng \cite[Theorem 2]{sheng} gives conditions for discarding trajectory order without losing the full symmetric-logarithmic-derivative quantum Fisher matrix. In the monitored qubit construction of that work with $r$ accessible labels per use, the minimum terminal alphabet for exact recovery of the joint flagged model has size $\binom{n+r-1}{r-1}$ \cite[Theorem 3]{sheng}. Uniformly expanding a type into its ordered trajectories while retaining the quantum system gives the recovery channel \cite[Supplement, Eq.~(S48)]{sheng}. Type compression and logarithmic terminal storage thus have a direct precedent. Here only $Y$ is observed. The latent pair $(X,E)$ and even its type can be unresolved. We recover the \emph{observed} law asymptotically and separately quantify the information lost relative to complete data. The same entropy-window weight governs decoding, tangential FI and the cost of simulating this law.

\textbf{Statistics and sensing.} The larger eigenvalue is recognizable as the location FI of a right-censored standard normal \cite{escobar}. The model-specific step is proving the reduction (\ref{cens}) for discrete readout. Finite-block sensing cliffs have also been studied with an equivalent-noise description of waveform uncertainty \cite{khan}. Here we use the exact discrete likelihood and resolve both score directions. Recovery thresholds in sparse regression \cite{reeves} concern a different observation law. The dimension dependence of memory has a quantum population-coding counterpart \cite{yang}. Syndrome-based noise inference and joint estimation of phase and diffusion have distinct precedents \cite{lechner,wagner,vid}. Our unknown flip rate acts \emph{after} mixing. If input visibility ${\mathcal V}$ is also unknown, the fixed-axis model depends on it and phase only through ${\mathcal V}\cos 2\theta$. No binary mixer can resolve this confounding without further settings or calibration.

\section{Finite blocks and the cost of discarding records}\label{sec:finite}
For each circuit let $N_{kj}(y)$ count inputs of weight $k$ with $|y\oplus gx|=j$. We evaluate the full law and derivatives from
\begin{equation}
 P_g(y)=\sum_{k,j}N_{kj}(y)p^k(1-p)^{n-k}m^j(1-m)^{n-j}.
\end{equation}
The maximum single-pair probability at each $y$, summed over $y$, gives $S_g$. For $U_g$ use only a unique minimizing pair, with its true probability. For the compressed FI sum probabilities and derivatives over \emph{all} outputs with the same label, including ties. Averaging only decoded counts would discard information and introduce selection bias.

To compute the counts, initialize $N_{k0}$ on the images of the weight-$k$ inputs. With $\mathcal A$ the hypercube adjacency operator on $y$, use
\[
 (j+1)N_{k,j+1}=\mathcal A N_{kj}-(n-j+1)N_{k,j-1},\quad N_{k,-1}=0 .
\]
This follows by counting neighbors one step closer to or farther from each image. The method is exponential in $n$. We cross-checked full matrices by independent channel propagation for every draw and setting.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{joint.pdf}
\caption{A. Limits at $m=.10$ with mean ordered eigenvalues at $n=16$ (dots). B. Solid lines use the entire string and dashed lines use the minimizing counts or tie symbol. Error bars give one standard error across matrices. Each noise level uses its own critical phase.}
\label{jointfig}
\end{figure}

\begin{table}[htbp]
\centering\small
\caption{At $m=.10$, $p_c=.12057255\ldots$, the gap between the full and compressed experiments remains sizable. Each statistic is averaged after computing it for each matrix. The last row is analytic. Finite rows test recovery and the forward statistic $B_g$ only. For $n\le59$ there are no safe bins, so the reverse channel of Theorem \ref{memory} always outputs a uniform string.}\label{tab:finite}\par\medskip
\begin{tabular}{rrrrrrrr}\toprule
$n$& Draws & $S_g$ & $U_g$ & $r_-$ & $r_+$ & $\eta(Y)$ & $\eta(B_g)$\\\midrule
8&160&.727&.588&.368&.755&.504&.451\\
12&96&.701&.534&.409&.772&.540&.453\\
16&20&.691&.529&.429&.783&.559&.470\\\midrule
Limit & &.500&.500&.500&.818&.618&.618\\\bottomrule
\end{tabular}
\end{table}

For Table~\ref{tab:finite} we drew independent ordered bases by successively sampling columns uniformly outside the current span. Settings share the draws at each size (Fig.~\ref{jointfig}). For off-center points we solve $h(p_n)=1-h(m)-a\sqrt{V_c/n}$ with $V_c$ at criticality, which gives the stated limiting coordinate. We omit $a=-1$ at $n=8$ because the target exceeds one. All 1,772 draw--setting pairs use $w_n=1$, also the width given in Theorem \ref{memory} at these sizes. At $n=16,m=.10,a=0$ the full phase fraction is $.5591\pm.0011$, compared with $.4702\pm.0012$ after compression. Matrix sampling uncertainty is much smaller than the gap. These finite blocks test the decoder and expose finite-size losses. They do not verify the limiting constants or the asymptotic memory rate.

\textbf{A finite-size limitation.} In Theorem \ref{memory}, $n-10\log_2(n+1)\le0$ for $1\le n\le59$. With this choice of cutoff there are no safe bins, so the specified reverse channel produces a uniform string throughout our numerical range. The FI calculations use the original $B_g$ without a safety cut. They test the forward statistic only. At $n=16,m=.10$ the relative phase FI loss at criticality is about $16\%$. Retaining the raw strings is prudent at these sizes. For $m=.10$ at criticality we computed $\tfrac12\sum_y |P_g(y)-2^{-n}|$ on the same draws. At $n=8,12,16$ respectively the means (standard errors) were $.4613\ (.0016)$, $.4840\ (.0010)$ and $.4908\ (.0014)$. They measure the uniform fallback alone. The three means establish neither monotonicity nor optimal finite-length performance.

A nonempty safe region need not have appreciable mass. At the same critical point, the true safe-bin probability $P(D_0)$ for the schedule of Theorem \ref{memory} is about $8.1\times10^{-7}$ at $n=60$, $.133$ at $10^4$ and $.396$ at $10^6$, with limit $1/2$. We sum independent binomial masses over bins whose upper count corner satisfies $C<n-t$, using monotonicity of $h_-$. This measures availability of safe true bins, not the TV error of reconstruction.

Uniform nonzero field multipliers give mean eigenvalues $(.424,.783)$ at $n=16$ and criticality for $m=.10$. Appendix \ref{extra} compares sizes.

\section{A fair comparison at two Ramsey settings}\label{sec:pair}
\subsection{Which information does an experiment measure?}
Write ${\mathcal V}$ for fringe visibility, distinct from dispersion $V$. At nominal working points $\pm\theta_w$ and a common small phase displacement $\delta$, let
\[
 p_\pm(\delta)=[1-{\mathcal V}\cos 2(\delta\pm\theta_w)]/2 .
\]
Treat the sign as observed. Suppose both settings have the same smooth output law conditional on $p$, with common nuisance parameters $\nu$ including $m$, gate noise and possibly ${\mathcal V}$. At $\delta=0$ the two laws agree, the phase derivatives are opposite and the nuisance derivatives agree. Equal allocation gives per-block FI
\[
 \tfrac12\sum_{\sigma=\pm1}
 \begin{pmatrix} A&\sigma C^\top\\\sigma C&B\end{pmatrix}
 =\begin{pmatrix}A&0\\0&B\end{pmatrix}.
\]
Thus the phase score is orthogonal to the nuisance span even if that span has redundant generators. This local statement does not ensure separate identification of all nuisance parameters. It assumes accurate centering and common noise. Interleaving is advisable under drift. A sign-dependent error or a common unknown phase offset can spoil the conclusion.

For either labeled setting at the center, denote the observed law of one complete $n$-probe block by $P_g(y;p,\nu)$. Holding nuisance parameters fixed, its FI about the population parameter $p$ is
\[
 I_{pp}^{(n)}=\sum_{y:P_g(y)>0}\frac{[\partial_p P_g(y;p,\nu)]^2}{P_g(y;p,\nu)} .
\]
Equal allocation averages over settings per block. Since $(\partial_\delta p_\pm)^2={\mathcal V}^2-(1-2p)^2$ at the center, normalization by $4n$ gives
\begin{equation}
 \eta_{\rm pair}=\frac{A}{4n}
 =\frac{{\mathcal V}^2-(1-2p)^2}{4n}\,I_{pp}^{(n)}.
\end{equation}
With noiseless reversible readout, $I_{pp}^{(n)}=n/[p(1-p)]$, hence $\eta_{\rm pair}=1$ at unit visibility. With detector flips, ideal gates and unit visibility, the paired fraction equals $R_{11}$, while a single setting with unknown $m$ has (\ref{eff}). At $m=.10$ the critical limits are $.6562$ paired and $.618$ single. The corresponding full sample means at $n=16$ are $.6112$ and $.5591$. Changing the design can reverse the asymptotic comparison with $.640$ while leaving both finite means below it. Away from criticality, at $p=.04$ and the same $m=.10$, the same twenty ideal mixers give paired fraction $.8364\pm.0013$ (mean and standard error). This calculation charges no gate errors.

\textbf{Local reference.} For an equatorial input of Bloch length ${\mathcal V}$, any projective axis with ideal mean $z$ has $(\partial_\delta z)^2\le4({\mathcal V}^2-z^2)$. With $b=1-2m$, the normalized single-probe FI is bounded by
\[
 b^2({\mathcal V}^2-z^2)/(1-b^2z^2)\le b^2 {\mathcal V}^2 .
\]
The chain rule extends this to adaptive local axes on fresh probes. Symmetric equatorial axes approaching quadrature attain the supremum locally for phase. Local data depend on $b{\mathcal V}$ and cannot separately identify both factors. The comparison concerns phase precision, with no requirement of a fixed precision for the other parameters.

\subsection{Readout errors, visibility and time budgets for four probes}
The asymptotic results assume ideal mixing. We now test the same per-probe information criterion on short circuits with noisy gates (Fig.~\ref{fig:gates}). We compare five- and six-CNOT sequences $g_5,g_6$ (Appendix \ref{extra}). Each gate independently replaces its addressed pair by a uniform pair with probability $\epsilon$. This population parameter cannot be identified directly with hardware infidelity. Idle-time relaxation and dephasing are omitted.

At $m=.10,p=.04,{\mathcal V}=1,\epsilon=.001$, fitting $m$ and $\epsilon$ at one setting gives $.34502$ for $g_6$. Knowing $\epsilon$ gives $.65459$. Pairing the settings gives $.68142$ even with both nuisance scores present. The analogous paired value for $g_5$ is $.66635$. Single-setting calibration penalties therefore cannot be extrapolated to all designs.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{circuits.pdf}
\caption{Paired phase information at $m=.10$ and $\epsilon=.001$. A. Each labeled setting receives half the shots. B. Both strategies have the same visibility. We maximize the circuit FI numerically over $(1-{\mathcal V})/2\le p\le1/2$ and divide by $b^2{\mathcal V}^2$. The dotted line marks equal information per probe.}\label{fig:gates}
\end{figure}

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
Peak FI / local limit & ${\mathcal V}=1$ & $.998$ & $.995$ & $.990$\\\midrule
Five CNOTs &1.082&1.037&0.987&0.926\\
Six CNOTs &1.068&1.041&1.009&0.967\\\bottomrule
\end{tabular}
\end{center}
At $m=.10$, the numerical break-even visibilities are $.99584$ and $.99400$ respectively for these sequences. Lower visibility restricts accessible $p$ and reduces the slope at a given $p$. At $.998$ even the six-gate example needs a cycle-time ratio below $1.0412$ to gain information per unit time. These comparisons allocate one detector outcome per probe, with no ancillas or repeated detection. As a resource check, copying the computational bit to a clean ancilla with an ideal CNOT and reading both with independent flips gives $b^2{\mathcal V}^2/[(1-m)^2+m^2]$ at quadrature in the same normalization. Indeed, only agreeing outcomes have nonzero phase derivatives. This yields $.7805$ at $m=.10,{\mathcal V}=1$ and uses twice as many detector outcomes.

\textbf{When does mixing help?} Table~\ref{tab:flip} shows how the relative performance of $g_6$ changes as readout improves. We reoptimize the excitation probability at each point.
\begin{table}[htbp]
\centering\small
\caption{Optimized paired phase information per probe for $g_6$ divided by the local limit at equal visibility and flip rate, with $\epsilon=.001$. Ratios above one favor mixing. The last column gives the flip rate at which the ratio crosses one. Cycle times are excluded.}\label{tab:flip}\par\medskip
\begin{tabular}{crrrrrrr}\toprule
$\mathcal V$ & $m=.01$ & $.03$ & $.05$ & $.07$ & $.10$ & $.15$ & $m_{\rm cross}$\\\midrule
1 & .966 & .992 & 1.016 & 1.038 & 1.068 & 1.110 & .0365\\
.998 & .942 & .964 & .986 & 1.009 & 1.041 & 1.089 & .0623\\
.995 & .918 & .936 & .955 & .977 & 1.009 & 1.061 & .0915\\\bottomrule
\end{tabular}
\end{table}
At $\mathcal V=.998$, reducing $m$ from $.10$ to $.05$ changes a $4.1\%$ gain into a $1.4\%$ loss. The crossing is circuit-specific. A different six-gate sequence already gives a ratio of $1.00063$ at $m=.060$ (Appendix \ref{extra}). Such a small margin leaves almost no room for extra cycle time.

With fitted visibility, a static displacement of approximately $0.03129$ radians removes the six-gate gain in the example of Appendix \ref{offset}.

\section{Discussion}
The transition distinguishes recovery of a microscopic string from inference about a macroscopic parameter. At the center, half the blocks can be decoded asymptotically. The remaining blocks still signal which side of a score cut was reached. Their contribution depends on the direction of the perturbation. Storage depends additionally on which alternatives the experiment must distinguish. In particular a whole strip on the high-entropy side can be represented at the leading cost of its boundary.

In the moving window, the cost of detailed reports depends on whether the recorder can exploit their intermittent occurrence. At the critical arc, allowing a zero-bit simulator raises the limiting TV error to one half. The surviving half of the reports forces a nonzero fixed rate for every smaller tolerance. A prefix code can instead spend in proportion to the fraction it retains.

The large-block results assume ideal reversible mixing. The short noisy circuits illustrate how to test a phase advantage under explicit resource constraints. No scaling of noisy gate depth, efficient decoder or hardware speedup is established. For the four-probe circuits studied here, better detectors eventually remove the per-probe gain because the local benchmark improves while mixing still incurs gate errors. An experimental test should record both setting labels and raw strings, measure the detector flip rate, visibility and cycle duration, and check the symmetry of the two likelihoods before using the paired bound.

\paragraph{Computational methods and data.} All numbers are model calculations. The \href{https://github.com/chinglinghsu/ramsey-readout/tree/1fc0dbdd926cbfd1d3a78f1fe077121dc7252f37}{GitHub repository \texttt{chinglinghsu/ramsey-readout} (commit \texttt{1fc0dbdd926c})} provides the draws, per-setting results, circuit definitions, scripts and software versions. Run \texttt{bash reproduce.sh} as described in the README. The main and field-multiplier seeds are 20261223 and 30261223. For all 1,772 matrix--setting pairs we compare normalized FI from integer counts and independent probability propagation with absolute tolerance $10^{-10}$ and zero relative tolerance. Circuit checks use complex steps of $10^{-18}$ and centered differences of step $10^{-6}$, with absolute tolerance $10^{-8}$ for the offset derivatives and centered paired FI checks. These are consistency tolerances. No separate reuse license is granted.

\paragraph{Disclosure of AI use.} OpenAI ChatGPT assisted substantially with formulating the results, developing proofs, writing and testing code, preparing figures, literature searches and drafting the manuscript. Anthropic Claude and Google Gemini provided additional AI critiques and suggested mathematical and experimental refinements. These included finite-field mixing, symmetric phase settings and the comparison of fixed and expected lengths. Cross-checks included rerunning numerical scripts and comparing distinct calculation methods. These checks do not constitute formal proof verification or independent human peer review.

\appendix
\section{Sensitivity to centering}\label{offset}
Fix $g_6$, $\theta_w=.19787$ radians, $m=.10$, $\epsilon=.001$ and ${\mathcal V}=.998$. We evaluate local FI at a static displacement $\delta_0$ with the settings held fixed. We project the phase score onto the orthogonal complement of the nuisance scores for the joint labeled pair of settings. The reference remains the optimally centered local supremum $.64{\mathcal V}^2$. This is a comparison against a fixed benchmark, without charging either strategy for tracking.

\begin{center}\small
\begin{tabular}{lrrrrr}\toprule
$|\delta_0|$ (radians) & 0 & .010 & .020 & .030 & .050\\\midrule
Known visibility &1.0412&1.0393&1.0335&1.0239&.9931\\
Fitted visibility &1.0412&1.0368&1.0240&1.0032&.9422\\\bottomrule
\end{tabular}
\end{center}
Entries are phase FI divided by the local benchmark, with $m$ and $\epsilon$ fitted throughout. For fitted visibility the crossing near $.03129$ radians ($1.79^\circ$ in the $\theta$ convention) is specific to this sequence and model. This static calculation does not model time-dependent drift or fit an independent unknown offset indistinguishable from the signal.

\section{Additional finite-block checks}\label{extra}
\textbf{Field multipliers.} With independent uniform nonzero multipliers in polynomial bases (primitive polynomials encoded in hexadecimal as \texttt{11D}, \texttt{1053}, \texttt{1100B}), we used the same sample sizes at $m=.10,a=0$. The mean full eigenvalue pairs were $(.368,.759)$, $(.414,.773)$ and $(.424,.783)$ in increasing size order. At $n=16$ their standard errors were $.0037$ and $.0004$. Condition (\ref{orbit}) equates limits without equating finite-size distributions.

\textbf{Circuit conventions.} Use one-based control--target pairs in time order, \[  g_5:\ 12,23,34,41,12,\qquad g_6:\ 12,23,24,31,41,12. \] After each CNOT independently replace the addressed pair by a uniform pair with probability $\epsilon$. This is a population model. Hardware infidelity cannot be substituted directly for $\epsilon$. We propagate all sixteen populations, differentiate in $p$, and check the paired FI independently by finite differences in $(\delta,m,\epsilon,{\mathcal V})$. The probability code uses zero-based indices. For the visibility sweep in Fig.~\ref{fig:gates}B the initial population grid has 81 equally spaced points. For the $g_6$ flip-rate sweep we sample 161 equally spaced $p$ values on $[(1-\mathcal V)/2,1/2]$, refine grid peaks within neighboring brackets, include both endpoints and solve for a crossing on $[.01,.15]$.

\textbf{Alternative circuits.} At $\mathcal V=.998$ and $\epsilon=.001$, breadth-first search over ordered CNOTs in lexicographic order selects one shortest word for each of the 20,160 invertible binary linear maps on four bits. For each word we evaluate 501 equally spaced populations on the same interval. At $m=.01,.03,.05,.055$ no sampled design beats the local limit. The identity attains it. At $m=.060$, the word $13,21,32,41,34,13$ at $p=.03593$ gives the ratio reported in the text. We cross-check selected maxima by complex-step differentiation. Other implementations of the same map and intermediate populations remain possible. The scan supplies examples, not a universal threshold.

\end{document}